\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.02in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Eight points are necessary and sufficient to force a three-dimensional expansion beyond five dimensions},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfkeywords={continuous expansions, monotone motions, Euclidean distance geometry, Gram matrices}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\I}{[0,1]}
\title{Eight points are necessary and sufficient to force a three-dimensional expansion beyond five dimensions}
\author{Peiwei Wu \qquad Qian Peng\thanks{Corresponding author.}\\[0.45em]
  \normalsize The University of Melbourne}
\date{November 2026}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext[0]{\parbox[t]{\dimexpr\linewidth-1.8em\relax}{%
  \textbf{2020 Mathematics Subject Classification.} Primary 51M16. Secondary 51K05.\\
  \textbf{Keywords.} Continuous expansions, monotone motions, Euclidean distance geometry, Gram matrices.}}
\endgroup
\begin{abstract}
Every expansion of at most seven labelled points in Euclidean three-space admits a continuous motion in five dimensions between the prescribed endpoint positions, with every pairwise distance nondecreasing. We give rational configurations of eight distinct points for which such a motion is impossible even if each distance is allowed to vary freely between its endpoint values. Thus eight points are necessary and sufficient to force a continuous expansion to use six dimensions. This answers the three-dimensional case of a question of Cheng, Tan and Zheng.
\end{abstract}

\section{Introduction}

For labelled configurations $p$ and $q$ in $\R^d$, write $p\preceq q$ if
$|p_i-p_j|\le |q_i-q_j|$ for all $i,j$. A \emph{continuous expansion} in
$\R^k$ is a family of continuous maps $x_i:\I\to\R^k$ for which every
$t\mapsto |x_i(t)-x_j(t)|$ is nondecreasing. We prescribe the endpoint
positions $x_i(0)=(p_i,0)$ and $x_i(1)=(q_i,0)$, using the standard embedding
of $\R^d$ in $\R^k$. One may instead prescribe just the two endpoint
distance matrices and allow any realizations of them.

The leapfrog construction of Bezdek and Connelly~\cite{bezdek} realizes
every expansion in $\R^{2d}$. Belk and Connelly~\cite[Question~2]{belk}
asked whether fewer than $(d+1)^2$ points could force the use of all
$2d$ dimensions. Cheng, Tan and Zheng independently constructed obstructions
with $(d+1)^2$ points and asked for the minimum in each
dimension~\cite[Theorem~1.4 and the final paragraph]{cheng}. Their construction
gives sixteen points in dimension three. We determine the least possible
number in this case.

\begin{theorem}\label{thm:main}
Every expansion of at most seven points in $\R^3$ admits a continuous
expansion in $\R^5$ with the prescribed positions at both endpoints.
There is an expansion $p\preceq q$ of eight distinct points with rational
endpoint coordinates for which even the weaker condition
\[
 |p_i-p_j|\le |x_i(t)-x_j(t)|\le |q_i-q_j|\qquad(i,j,\ t\in\I)
\]
is impossible for a continuous motion in $\R^5$ between congruent copies
of $p$ and $q$. Thus the least number that can force dimension six is eight
under either endpoint convention.
\end{theorem}

The obstruction uses a rigid tetrahedron to leave only two normal
directions in $\R^5$. The bound at seven starts from the Gram-matrix
construction for generic configurations in our earlier work~\cite{seven}.
To cover arbitrary configurations, we first take a limit of distance
profiles and then choose continuous coordinates for the limiting profile.
The corresponding point threshold for passing from $d$ to more than
$d+2$ dimensions in the range $d\ge6$ is treated in~\cite{higher}.

\section{The obstruction at eight points}

The four vertices of a rigid tetrahedron span a three-flat throughout any
motion in $\R^5$. We pair one mobile point with each vertex and hold its
distances to the other three vertices fixed. Its remaining distance to
the tetrahedron then determines both its projection to the three-flat and
the length of its normal component. Lower bounds on distances between
mobile points will force their normal components to have pairwise negative
inner products. The use of a simplex and obtuse vectors in its normal
space goes back to Belk and Connelly and to Cheng, Tan and Zheng~\cite{belk,cheng}.

Let $v_1,\ldots,v_4$ be $(1,1,1),(1,-1,-1),(-1,1,-1),(-1,-1,1)$.
Then $\sum v_i=0$, $|v_i|^2=3$, and $\ip{v_i}{v_j}=-1$ for $i\ne j$.
Take the $v_i$ as the four anchors at both endpoints. Mobile $i$ starts
at $2v_i$ and finishes at $-8v_i/3$. Figure~\ref{fig:initial-eight} shows
the initial configuration and the three fixed distances for mobile~1.
The endpoint squared distances are as follows.
\begin{center}
\begin{tabular}{@{}lrrr@{}}\toprule
Pair & Multiplicity & Initial & Final\\\midrule
Two anchors & 6 & 8 & 8\\
Mobile and its own anchor & 4 & 3 & $121/3$\\
Mobile and a different anchor & 12 & 19 & 19\\
Two mobiles & 6 & 32 & $512/9$\\\bottomrule
\end{tabular}
\end{center}
The table verifies $p\preceq q$ and shows that the points at either endpoint
are distinct.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x={(0.210cm,0.616cm)},y={(0.945cm,-0.434cm)},z={(0.693cm,0.378cm)},
  anchor edge/.style={draw=black!47,thin},
  pairing/.style={draw=black!65,dashed},
  fixed distance/.style={draw=blue!65!black,thick},
  every node/.style={font=\small}]
  \coordinate (v1) at (1,1,1);
  \coordinate (v2) at (1,-1,-1);
  \coordinate (v3) at (-1,1,-1);
  \coordinate (v4) at (-1,-1,1);
  \coordinate (m1) at (2,2,2);
  \coordinate (m2) at (2,-2,-2);
  \coordinate (m3) at (-2,2,-2);
  \coordinate (m4) at (-2,-2,2);
  \draw[anchor edge] (v1)--(v2)--(v3)--(v1)--(v4)--(v2) (v4)--(v3);
  \foreach \i in {1,2,3,4} {
    \draw[pairing] (v\i)--(m\i);
  }
  \foreach \j in {2,3,4} {
    \draw[fixed distance] (m1)--(v\j);
  }
  \foreach \i in {1,2,3,4} {
    \fill (v\i) circle[radius=1.4pt];
    \draw[fill=white] (m\i) circle[radius=1.8pt];
  }
  \node[below right] at (v1) {$v_1$};
  \node[above] at (v2) {$v_2$};
  \node[below right] at (v3) {$v_3$};
  \node[above right] at (v4) {$v_4$};
  \node[right] at (m1) {$2v_1$};
  \node[left] at (m2) {$2v_2$};
  \node[below] at (m3) {$2v_3$};
  \node[below left,xshift=-0.6ex] at (m4) {$2v_4$};
\end{tikzpicture}
\caption{Projection of the initial configuration. Gray edges join the four
anchors. Dashed segments pair the mobile points with their own anchors.
The three solid blue segments show the distances fixed at $\sqrt{19}$
for mobile~1. The same rule holds for each mobile point and its three
unpaired anchors.}
\label{fig:initial-eight}
\end{figure}

Suppose a motion satisfies all the endpoint intervals. Let $\delta_i$ be
the instantaneous distance from mobile $i$ to its own anchor and set
\[
 a_i=\frac{3(\delta_i^2-3)}{112}.
\]
The parameters start at zero, end at one, and stay in $[0,1]$. To make
them simultaneously small with at least one positive, choose a time when
$\sum_i a_i=1/4$, which exists by continuity. At that time the anchor
tetrahedron is congruent to the original one. Apply a single Euclidean
isometry to place its vertices at $v_1,\ldots,v_4$ in $\R^3\times\{0\}$.

Let $x_i$ denote the aligned mobile and write $x_i=(y_i,w_i)\in\R^3\oplus\R^2$. Summing $|x_i-v_j|^2$ over $j$, and then subtracting the four individual distance equations, gives
\begin{align}
 |x_i|^2&=12+\tfrac{28}{3}a_i, &
 y_i&=\bigl(2-\tfrac{14}{3}a_i\bigr)v_i, &
 |w_i|^2&=\tfrac{196}{3}a_i(1-a_i).\label{eq:shadow}
\end{align}
Indeed the four anchor equations determine $\ip{y_i}{v_j}$, and the $v_j$ span $\R^3$. For $i\ne j$ the lower bound $|x_i-x_j|^2\ge32$ now gives
\begin{equation}\label{eq:obtuse}
 2\ip{w_i}{w_j}
 \le -\tfrac{28}{3}(a_i+a_j)+\tfrac{392}{9}a_ia_j
 \le -\tfrac{35}{9}(a_i+a_j).
\end{equation}
For the second inequality use $0\le a_i,a_j\le1/4$ and add $a_ia_j\le a_i/4$ to $a_ia_j\le a_j/4$. At least one $a_i$ is positive. If any $a_j$ vanishes, \eqref{eq:shadow} gives $w_j=0$, contradicting \eqref{eq:obtuse} for that positive $a_i$. Hence all four $a_i$ are positive, and all six inner products in the normal plane are strictly negative. In circular order each successive gap between four such directions would exceed $\pi/2$, contradicting a total angle of $2\pi$. This proves the eight-point obstruction.

The classical leapfrog construction gives a motion in six dimensions for
the same endpoints. For $p_i,q_i\in\R^3$ it takes the form
\[
 x_i(t)=\big((1-t)p_i+tq_i,\ \sqrt{t(1-t)}(p_i-q_i)\big)\in\R^3\oplus\R^3 .
\]
The squared distance between labels $i,j$ is
$(1-t)|p_i-p_j|^2+t|q_i-q_j|^2$ and is therefore nondecreasing.

\section{A distance profile for seven points}

We construct a contraction and then reverse time. For seven labels the
space of coefficient vectors of sum zero has dimension six, so the
straight interpolation of the endpoint Gram forms can have rank six.
The generic construction in~\cite{seven} splits the squared-distance
changes into two classes. A separate parameter for each class allows
the interpolation to follow the boundary of the positive semidefinite
cone, where the rank is at most five.

First assume that every four-point subset of each endpoint is affinely
independent and that $\delta_{ij}=|p_i-p_j|^2-|q_i-q_j|^2>0$ for $i\ne j$.

On $H=\{c\in\R^7:\sum_i c_i=0\}$ define
\[
 G_x(c)=\Big|\sum_i c_i x_i\Big|^2=-\sum_{i<j}|x_i-x_j|^2c_i c_j.
\]
Choose an affine dependence $z$ on five labels of $q$. All five
coefficients are nonzero, and at least three have the same sign. Choose
a dependence $w$ for $p$ on three such labels and the two outside the
support of $z$, extending both vectors by zeros. Put the pair $ij$ in
$A$ if $w_iw_j>0$ or $z_iz_j>0$, and in $B$ otherwise. Use $A$ and $B$
also for the corresponding partial sums of
$\sum_{i<j}\delta_{ij}c_ic_j=G_q-G_p$.
Then $A(z)>0$ and $B(w)<0$. If a pair enters $A$ through $w_iw_j>0$ and
both corresponding $z$ coefficients are nonzero, its labels belong to
the overlap, where the $z$ coefficients have the same sign. Thus each
term in $A(z)$ is nonnegative and each pair in the overlap contributes
positively. Each term in $B(w)$ is nonpositive. A nonzero coefficient of
$w$ outside the support of $z$ has a partner of opposite sign, giving a
strictly negative term in $B(w)$.

Set $M(t,s)=G_p+tB+sA$. Its diagonal $M(t,t)$ is feasible (positive semidefinite). For fixed $0\le t\le1$ take the least feasible $s=f(t)$. The slice is closed and evaluating at $w$ bounds it below by $-tB(w)/A(w)\ge0$, since $G_p(w)=0$ and $A(w)=G_q(w)-B(w)>0$. Thus $0\le f(t)\le t$. Evaluation at $z$ gives $f(t)\ge1+(1-t)B(z)/A(z)$, so $f(1)=1$. Convexity of the feasible set gives convexity of $f$. The endpoint bounds ensure continuity there; in the interior finite convexity suffices. The bound $0=f(0)\le f(t)$ then gives monotonicity. At the minimum the form is singular, since positive definiteness is open. On the six-dimensional space $H$ its rank is therefore at most five.

Evaluating $M(t,f(t))$ at $e_i-e_j$ gives $|p_i-p_j|^2-\delta_{ij}s_{ij}(t)$
with $s_{ij}=f$ on $A$ and $s_{ij}(t)=t$ on $B$. Every distance is
continuous and nonincreasing, and at each time positive semidefinite
factorization gives a common realization of the distances in $\R^5$.

For the limit, the distances in different approximating motions could
change at different rates. Using the total decrease in pair distances
to reparametrize each motion gives a uniform Lipschitz bound.

\begin{lemma}\label{lem:limit}
For every seven-point contraction in $\R^3$, including coincident labels and unchanged edges, there exist continuous nonincreasing pair distances with the prescribed endpoints, simultaneously realizable in $\R^5$ at each time.
\end{lemma}
\begin{proof}
Index labels by $i=0,\ldots,6$ and put $h_i=(i,i^2,i^3)$. For small $a>0$ take
\[
 p^a_i=(1-a^2)p_i+a^2h_i,\qquad q^a_i=(1-a)q_i+a^3h_i.
\]
Every affine four-point determinant is a polynomial in $a$ which is nonzero at $a=1$ by the Vandermonde determinant. For each pair with equal positive lengths, the terminal length decreases to first order while the initial length changes by $O(a^2)$. For an initially coincident pair, both unperturbed differences vanish and the two lengths are $a^2|h_i-h_j|$ and $a^3|h_i-h_j|$. Strict original inequalities persist. Finitely many conditions suffice, so all sufficiently small positive $a$ give generic strict contractions.

Write $d_e(t)$ for a generic profile, summing over ordered pairs $e$ including the diagonal, and let $V(t)=\sum_e d_e(t)$. The homeomorphism
\[
 c(t)=\frac{t+V(0)-V(t)}{1+V(0)-V(1)}
\]
reparametrizes all distances at once. Between two times the decrease of an
individual distance is bounded by the decrease of $V$. Thus every
$d_e\circ c^{-1}$ has Lipschitz constant at most $1+V(0)$, uniformly bounded
along the approximants. Choose a realizing configuration at every time,
with one label at the origin. All points lie in a common compact ball.
Product compactness over times and labels gives a pointwise convergent
subnet of these configurations. The limiting distances retain their
endpoint values, monotonicity and Lipschitz bound. The limiting coordinates
realize them at each time.
\end{proof}

\section{Continuous coordinates and fixed endpoints}

The limiting realizations need not vary continuously. We choose
continuous coordinates by taking one vector as a local reference direction
and applying induction on its orthogonal complement. This allows the
rank to change during the motion.

\begin{lemma}\label{lem:lift}
Let $G(t)$ be an entrywise continuous path of Gram matrices on a compact real interval with finitely many labels. If each $G(t)$ is realizable in $\R^k$, there exist continuous labelled vectors in $\R^k$ with these Gram matrices.
\end{lemma}
\begin{proof}
Induct on $k$, the case $k=0$ being immediate. Near a time with $G_{pp}>0$ put $u_i=G_{ip}/\sqrt{G_{pp}}$. In any realization rotate the $p$th vector onto the first coordinate axis. The residual $G_{ij}-u_i u_j$ is then realizable in $\R^{k-1}$ and continuous on that neighborhood. The induction hypothesis lifts the residual on any closed subinterval of the neighborhood. Appending the coordinate $u_i$ gives a lift. Two realizations of one Gram matrix differ by an orthogonal transformation, since the isometry between their spans extends to the ambient space. We may therefore prescribe the value of a local lift at any one time.

Set $E(t)=\sum_i\sqrt{G_{ii}(t)}$. On a compact subinterval where $E>0$, finitely many pivot neighborhoods cover the subinterval. A subdivision subordinate to this cover and successive orthogonal alignment at the joins give a continuous lift there. On each interval component of $\{E>0\}$ exhaust the component by nested compact intervals, extending at the two ends and matching the preceding lift at each join. Include an interval endpoint if it lies in the component. Set all vectors to zero where $E=0$. Their norms are bounded by $E$, so continuity also holds at every zero, including accumulation points of components.
\end{proof}

This is the Gram-matrix case of continuous path lifting for compact group
orbit spaces~\cite[Ch.~11]{rainer}.

\begin{proof}[Completion of Theorem~\ref{thm:main}]
For the distances in Lemma~\ref{lem:limit}, anchor label $0$ and form the matrix
\[
 G_{ij}(t)=\tfrac12\big(d_{i0}(t)^2+d_{j0}(t)^2-d_{ij}(t)^2\big).
\]
It is continuous and has pointwise realizations in $\R^5$. Lemma~\ref{lem:lift} yields continuous coordinates. Reverse time for an expansion.

First align the initial endpoint to its prescribed positions by a single affine isometry. At the final endpoint a second affine isometry $x\mapsto Ox+b$ gives the desired positions. The terminal configuration after applying this isometry lies in the standard three-flat. If $\det O=-1$, compose on the target side with a reflection fixing that flat pointwise. The resulting affine map still sends every terminal point to the prescribed position, and its orthogonal part lies in $SO(5)$. Join it continuously to the identity in the group of direct Euclidean isometries and apply this family to the motion. This corrects both endpoints and preserves every distance at every time.

For $1\le n<7$, repeat the first label until there are seven and then restrict the resulting motion. The empty configuration admits a constant motion. The eight-point example proves sharpness under both endpoint conventions.
\end{proof}

\paragraph{Formal verification.}
The point threshold and the stronger interval obstruction are formalized
in Lean~4 as \texttt{SharpEight.minimum\_eight} and
\texttt{TetraFlap.no\_interval\_path}. The
\href{https://github.com/PEIWEIWU-AYS/eight-point-continuous-expansion/releases/tag/v1.0.0}{tagged release}
contains the proof sources and verification instructions.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng chose to determine the least number of points
that could force a sixth dimension, directed the investigation and
literature search, and prepared the manuscript. They used OpenAI Codex
to develop the geometric obstruction and the compactness argument for
the seven-point case. Codex also assisted with the Lean formalization,
its verification, and the drafting and revision of the manuscript.

\end{document}